\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[Two shapes of maximal degree $135$ in the plane Jacobian problem]{Two shapes of maximal degree $135$ in the plane Jacobian problem:\\ exclusion of the degree pairs $(135,90)$ and $(90,135)$ with corners $(9,36)$ and $(17/9,4)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026; revised 23 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, two shapes have
starting corner $(9,36)$ and final corner $(17/9,4)$: the standard $(3,2)$-pairs of degrees
$(135,90)$ and the standard $(2,3)$-pairs of degrees $(90,135)$. We show that no such pair
exists, when it is normalised as in Corollary 5.21 of Guccione--Guccione--Valqui. The two
sides of the Newton polygon are described by the results of Guccione--Guccione--Valqui. In
suitable polynomial coordinates the pair is confined to an explicit finite system of
polynomial equations. Its leading part is a pair of polynomials of degrees $12$ and $8$ in
one variable with $3p_3q_2'-2p_3'q_2$ constant, which is unique up to the symmetries of the
system and has rational coefficients; the remaining equations are then solved by three
steps of linear algebra over $\mathbb Q$, and the $29$ compatibility conditions, polynomials
in five unknowns, generate the unit ideal. The computation is exact and is reproduced by an
ancillary script (SymPy, and Singular for one Gr\"obner basis). All statements are proved
relative to the cited results. Nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)$ is $(3,2)$ or $(2,3)$. We use the notation of \cite{GGV1}:
for a weight $(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the
leading form, $\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points;
$L^{(l)}=K[x^{\pm1/l},y]$. \emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and
their \emph{regular corners} are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put
$t:=x^2y^9$.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(m,n)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=45m$,
$\deg Q=45n$, starting triple $\bigl((9,36),(1,0),(9,-2)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}. Thus:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):9i-2j\le 9m\}$, that of $Q$ in $\{9i-2j\le 9n\}$, and
\[
\ell_{9,-2}(P)=\lambda_P\bigl(x\,h(t)\bigr)^m,\qquad \ell_{9,-2}(Q)=\lambda_Q\bigl(x\,h(t)\bigr)^n,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $4$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}.
\end{enumerate}
Moreover $h$ has a single root: $h=(t-c)^4$ with $c\in K^\times$.
\end{hypothesis}
\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}, neither for $(m,n)=(3,2)$ nor for
$(m,n)=(2,3)$.
\end{theorem}
\begin{remark}\label{roots}
A root of multiplicity $k$ of $h$ which satisfies inequality (5.9) of
\cite[Proposition 5.18]{GGV1}, that is $mk\ge\frac{9m}7$, generates the regular corner
$(1,0)+k(2/9,1)$ of an $(m,n)$-pair in $L^{(9)}$, and such a root exists
\cite[Propositions 5.16, 5.18]{GGV1}; so $k\ge2$. The last condition of the standing data is
the case $k=4$, with corner $(17/9,4)$: these are the two shapes with corners $(9,36)$,
$(17/9,4)$ of \cite[Section 6]{GGV4} (the line through these two points has direction
$(9,-2)$ and meets the horizontal axis at $(1,0)$, and $(17/9,4)=(1,0)+4(2/9,1)$). If $h$ has no root of multiplicity at least $3$, then
$k=2$, which is impossible: the point $(13/9,2)$ admits neither Case I (the direction would be
$(81,-56)$, with no admissible starting point in \cite[Proposition 5.13]{GGV1}) nor Case II
($\gcd(13,2)=1$) of \cite[Proposition 5.19]{GGV1}, and Case III keeps the same point and
leads to Case I or Case II. The remaining case
$h=(t-c)^3(t-c')$, with corner $(15/9,3)$, is not excluded by this arithmetic; for it we rely
on \cite{GGV4}, where no shape with these two corners is listed. We found no exclusion of the
two shapes of the standing data in the literature we searched; their novelty is not
otherwise verified. The preprint \cite{GGHV17} of the four authors discards all cases
with $\max\{\deg P,\deg Q\}\le150$ except $(75,125)$, using a formula for the intersection
number of a Jacobian pair; in the later version of that work \cite{GGHV19} only an inequality
is obtained, and the authors state that the infinite families cannot be discarded in this
way. They treat in \cite{GGHV22} the shapes of degree below $125$ and obtain the bound $108$.
\end{remark}

\section{The left side}
\begin{lemma}\label{left}
There are $\gamma_2,\gamma_3\in K$ such that
\[
\hat P(z,v):=P\bigl(zv^4+\gamma_2v^2+\gamma_3v^3,\,v^{-1}\bigr),\qquad
\hat Q(z,v):=Q\bigl(zv^4+\gamma_2v^2+\gamma_3v^3,\,v^{-1}\bigr)
\]
are polynomials in $z,v$. Give $z$ the weight $1$ and $v$ the weight $2$. Then $\hat P$ has
weighted degree $9m$ with top form $\lambda_P\bigl(z(z^2-cv)^4\bigr)^m$, $\hat Q$ has weighted
degree $9n$ with top form $\lambda_Q\bigl(z(z^2-cv)^4\bigr)^n$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v^2 .
\]
\end{lemma}
\begin{proof}
The argument is the one of \cite[Section 4, Case $(7,21)$]{GGHV22}; we give it in detail.
Apply the flip $\psi_1$ of \cite[Section 8]{GGV1}, so that the weight $(9,-2)$ becomes
$(\rho_0,\sigma_0)=(-2,9)$, with $\st_{\rho_0,\sigma_0}=m(36,9)$ and $\en_{\rho_0,\sigma_0}=m(0,1)$
for the flipped $P$, and $\frac1m\st(P)=\frac1n\st(Q)=(36,9)$. Let $F$ be the element of
\cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$; then $v_{-2,9}(F)=7$. If $\st(F)=(1,1)$ then
$\en(F)\ne(1,1)$, since $F$ is not a monomial \cite[Remark 2.5]{GGV1}, so
$\en(F)\sim\en(P)\sim(0,1)$ and $\en(F)=(0,7/9)$, which is impossible; hence
$\st(F)\sim(36,9)$, so $\st(F)=(28,7)=\frac79(36,9)$ and $q=9$ in
\cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair (its hypotheses hold
with $(a/l,b)=(36,9)$, and $\rho_0+\sigma_0>0$), and to every pair obtained from it by a
translation of the second variable by a Laurent monomial in the first which leaves
$\ell_{\rho_0,\sigma_0}$ unchanged: such a pair lies in $L^{(1)}$, the degrees $v_{1,1}$,
$v_{0,1}$ of the flipped pair are unchanged, and so is $F$ (the element $G_0$ of
\cite[Theorem 2.6]{GGV1} can be kept, and $(0,7/9)$ is excluded in $L^{(1)}$ as well). It
yields: for every weight $(\rho,\sigma)$ between $(1,-4)$ and $(\rho_0,\sigma_0)$ at which the pair
has an edge, and such that the value of $P$ is positive at all weights from $(\rho,\sigma)$ to
$(\rho_0,\sigma_0)$, the edge form of $P$ is a power $R^{9m}$.

In the original variables, consider the weights $(-s,1)$ with $s<4$. The point
$(9m,36m)=\en_{9,-2}(P)$ is the starting point of the edge of $P$ at
$\operatorname{Succ}_P(1,0)$: an edge with a direction strictly between $(9,-2)$ and $(1,1)$
starting at $(9m,36m)$ would end at a point with $v_{1,1}>45m=\deg P$
\cite[Remark 1.8]{GGV1}, and by the condition on $\operatorname{Succ}_P(1,0)$ there is no
direction of $P$ in $](1,0),(-1,1)]$; then \cite[Proposition 3.7]{GGV1} applies. As
long as $(9m,36m)$ is the starting point of an edge of weight $(-s,1)$ with $s<4$, the value
of $P$ there is $9m(4-s)>0$, the point $(9m,36m)$ is leading at all weights from $(9,-2)$ to
$(-s,1)$, where the value of $P$ is therefore positive as well, and the edge form is a power $R^{9m}$ with $R$ a
$(-s,1)$-homogeneous element of $K[x,y^{\pm1}]$ whose only possible monomials are $xy^4$ and
$y^{4-s}$; so the form is $(xy^4-\gamma y^{4-s})^{9m}$ up to a constant, $s\in\mathbb Z$, and
$s\ge2$ by the condition on $\operatorname{Succ}_P(1,0)$, that is $s\in\{2,3\}$. The
translation $x\mapsto x+\gamma y^{-s}$ removes this edge and leaves unchanged the leading forms
at the weights between $(9,-2)$ and $(-s,1)$, while the $(-s,1)$-form becomes the monomial
$x^{9m}y^{36m}$ (\cite[Proposition 3.9]{GGV1}, applied after the flip); so the next edge starting at $(9m,36m)$, if
any, has a larger $s$. After at most two such translations ($s=2$, then $s=3$; we write
$\gamma_2,\gamma_3$ for the constants, which may be $0$) no edge of weight $(-s,1)$, $s<4$,
starts at $(9m,36m)$. Since the weight $(-4,1)$ lies within a half-turn of $(9,-2)$, the
point $(9m,36m)$ is then still leading for $(-4,1)$
\cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every monomial $x^iy^j$ of the translated
$P$ satisfies $j\le 4i$, that is, $x^iy^j=z^iv^{4i-j}$ is a monomial in $z=xy^4$, $v=y^{-1}$.

For $Q$: at a weight $(-s,1)$, $s\in\{2,3\}$, where $P$ has an edge as above,
\cite[Proposition 7.3]{GGV1} with $T_0=Q$ gives $[\ell(Q),\ell(P)]=0$ and proportional values,
so $\ell(Q)\sim R^{9n}$ (the element $R=xy^4-\gamma y^{4-s}$, $\gamma\ne0$, is not a proper
power) and the same translation applies. For the pair obtained after the translations and
$3\le s<4$, the values of $P$ and $Q$ are positive, because $(9m,36m)$ and $(9n,36n)$ are in
the supports; the leading forms commute by \cite[Proposition 1.13]{GGV1} (the sum of the
values exceeds $1-s$), so $\ell_{-s,1}(Q)$ is proportional to a power of the monomial
$\ell_{-s,1}(P)$ \cite[Proposition 2.1(2)]{GGV1}, hence a monomial at a point $(i,4i)$; by (D1)
such a point of the support has $i\le9n$, and $(9n,36n)$ is in the support, so
$j-si\le9n(4-s)$ on the support of the translated $Q$. Letting $s$ tend to $4$ gives
$j\le4i$ there.

A translation $x\mapsto x+\gamma y^{-s}$, $s\in\{2,3\}$, replaces $x^iy^j$ by monomials
$x^{i-r}y^{j-sr}$ of $(9,-2)$-weight $9i-2j-(9-2s)r$, so (D1) holds for the translated pair
with the same leading forms. Since $x^iy^j=z^iv^{4i-j}$ has $9i-2j=i+2(4i-j)$, the bound
$9i-2j\le9m$ is the weighted degree bound, and for $x=zv^4$, $y=v^{-1}$ one has
$t=z^2v^{-1}$ and $x(t-c)^4=z(z^2-cv)^4$, which gives the top forms. The Jacobian follows
from $dx\wedge dy=-v^2\,dz\wedge dv$.
\end{proof}

\section{The right side}
Write $X:=x^{1/9}$, so that $L^{(9)}=K[X^{\pm1},y]$.
\begin{lemma}\label{corner}
There are $\lambda\in K^\times$ with $\lambda^9=c$ and $\lambda_3\in K$ such that, with
\[
Y:=\eta+\lambda X^{-2}+\lambda_3X^{-3},\qquad
P_1(X,\eta):=P\bigl(X^9,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^9,Y\bigr),
\]
and with the weight $W(X^i\eta^j):=i-4j$, every monomial of $P_1$ has $W\le m$ and every
monomial of $Q_1$ has $W\le n$.
\end{lemma}
\begin{proof}
In $\tilde z:=x^{2/9}y$ one has $\ell_{9,-2}(P)=\lambda_Px^m(\tilde z^9-c)^{4m}$, so every root
$\lambda$ of $\tilde z^9=c$ has multiplicity
$4m\ge\frac{m}{l}\frac{a\rho+bl\sigma}{\rho+\sigma}=\frac{9m}{7}$ (with $l=1$, $(a,b)=(9,36)$,
$(\rho,\sigma)=(9,-2)$). By \cite[Proposition 5.18]{GGV1} the automorphism
$\varphi(y)=y+\lambda x^{-2/9}$ gives an $(m,n)$-pair $(\varphi P,\varphi Q)$ in $L^{(9)}$ with a
regular corner at $A_1:=(1,0)+4(2/9,1)=(17/9,4)$, of direction $(\rho',\sigma')<(9,-2)$. We
follow this corner as in the proof of \cite[Proposition 5.19]{GGV1}. Case II is impossible,
because \cite[Proposition 5.14(4)]{GGV1} requires $\gcd(17,4)>1$; this holds at every step
below, since it depends only on the point $A_1$. In Case III,
\cite[Proposition 5.17]{GGV1} gives $\rho'\mid9$, and the translation
$y\mapsto y+\lambda'x^{\sigma'/\rho'}$ produces an $(m,n)$-pair in $L^{(9)}$ with a regular
corner at the same point $A_1$ and a smaller direction. After finitely many steps Case I
occurs, for a pair $(P_1,Q_1)$ and a direction $(\rho,\sigma)$. There
$v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1}, while
$\en(P_1)=mA_1=\frac mn\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$m(\tfrac{17}{9}\rho+4\sigma)=\tfrac m5(\rho+\sigma)$, that is $(\rho,\sigma)=(9,-4)$,
$v(P_1)=m$, $v(Q_1)=n$. The directions of the Case III steps decrease strictly from $(9,-2)$
and stay larger than the direction $(9,-4)$ of the final Case I corner, which is determined
by the point $A_1$; they have $\rho'\in\{1,3,9\}$. The only such direction is $(3,-1)$, so
there is at most one such step, a translation $y\mapsto y+\lambda_3x^{-1/3}$. Finally
$v_{9,-4}(x^{i/9}y^j)=i-4j$.
\end{proof}

\section{Common coordinates}
Let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W=i-4j\ge r$. It is a
ring containing $K[X^{\pm1},\eta]$; for $f\ne0$ let $W(f)$ be the largest weight of its terms
and $\ell(f)$ the sum of the terms of that weight. Then $\ell(fg)=\ell(f)\ell(g)$ and
$W(fg)=W(f)+W(g)$, and $1+\varepsilon$ is invertible in $\mathcal A$ when $W(\varepsilon)<0$.
\begin{lemma}\label{coord}
Let $\gamma_2,\gamma_3$, $\lambda,\lambda_3$ be as in Lemmas~\ref{left} and~\ref{corner}, and put
\[
\zeta:=z^2-c\,v-\kappa_1z-\kappa_0,\qquad \kappa_1:=9\lambda^3\lambda_3,\quad
\kappa_0:=-9\lambda^6\lambda_3^2 .
\]
Then $K[z,v]=K[z,\zeta]$. Write $\hat P=\sum p_{ab}z^a\zeta^b$ and $\hat Q=\sum q_{ab}z^a\zeta^b$.
Then $p_{ab}\ne0$ implies $a\le m$ and $a+2b\le9m$; $q_{ab}\ne0$ implies $a\le n$ and
$a+2b\le9n$. Moreover the part of $\hat P$ with $a+2b=9m$ is $\lambda_Pz^m\zeta^{4m}$, the part
of $\hat Q$ with $a+2b=9n$ is $\lambda_Qz^n\zeta^{4n}$, and
\[
\hat P_z\hat Q_\zeta-\hat P_\zeta\hat Q_z=\frac{J}{c^3}\,\bigl(z^2-\kappa_1z-\kappa_0-\zeta\bigr)^2.
\]
\end{lemma}
\begin{proof}
Since $c\ne0$, $v=(z^2-\kappa_1z-\kappa_0-\zeta)/c$, so $K[z,v]=K[z,\zeta]$; giving $\zeta$ the
weight $2$, this substitution does not increase the weighted degree of Lemma~\ref{left},
which gives the bounds on $a+2b$, and since $z^2-cv=\zeta+\kappa_1z+\kappa_0$ the top forms
become $\lambda_Pz^m\zeta^{4m}$ and $\lambda_Qz^n\zeta^{4n}$. In $\mathcal A$ the element $Y$ of
Lemma~\ref{corner} is $\lambda X^{-2}(1+\varepsilon)$ with $W(\varepsilon)<0$; it is invertible.
The assignment $v\mapsto Y^{-1}$, $z\mapsto X^9Y^4-\gamma_2Y^2-\gamma_3Y$ defines a ring
morphism $K[z,v]\to\mathcal A$ which sends $\hat P$ to $P_1$ and $\hat Q$ to $Q_1$, because
$P(x,y)=\hat P\bigl((x-\gamma_2y^{-2}-\gamma_3y^{-3})y^4,y^{-1}\bigr)$ in $K[x,y^{\pm1}]$.
Expanding (ancillary script), the image of $z$ has $W=1$ and leading term $\lambda^4X$, and
the image of $\zeta$ has $W=0$ and leading term $9\lambda^7\eta X^4$: the terms of weights $2$
and $1$ and the constant term cancel by the choice of $c=\lambda^9$, $\kappa_1$, $\kappa_0$.
Hence the image of $z^a\zeta^b$ has leading term a non-zero multiple of $\eta^bX^{a+4b}$, of
weight $a$, and these monomials are distinct for distinct $(a,b)$. Therefore, for a non-zero
polynomial, the value of $W$ on the image of $\sum c_{ab}z^a\zeta^b$ is
$\max\{a:c_{ab}\ne0\}$. Lemma~\ref{corner} gives the bounds $m$ and $n$. Finally
$dz\wedge d\zeta=-c\,dz\wedge dv$, so the bracket in $(z,\zeta)$ is $-\frac1c$ times the bracket
in $(z,v)$, which is $-Jv^2$ by Lemma~\ref{left}.
\end{proof}

\section{The finite system}
Let $(U,V):=(\hat P,\hat Q)$ if $(m,n)=(3,2)$ and $(U,V):=(\hat Q,\hat P)$ if $(m,n)=(2,3)$.
Writing again $z$ for $z-\kappa_1/2$ (this replaces $\kappa_1$ by $0$, changes $\kappa_0$, and
preserves all the statements of Lemma~\ref{coord}, the leading terms of the images and the
weighted degrees being unchanged), and $x$ for $\zeta$, a pair as in the standing data yields
in both cases a solution of the following system.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $U=z^3u_3+z^2u_2+zu_1+u_0$ and $V=z^2v_2+zv_1+v_0$ with $u_i,v_i\in K[x]$,
$\deg u_3=12$, $\deg u_2\le12$, $\deg u_1\le12$, $\deg u_0\le13$, $\deg v_2=8$, $\deg v_1\le8$,
$\deg v_0\le8$.
\item $U_zV_x-U_xV_z=J'\,(z^2-\kappa-x)^2$ with $J'\in K^\times$, $\kappa\in K$.
\end{enumerate}
Indeed the bounds $a\le3$, $a+2b\le27$ for $U$ and $a\le2$, $a+2b\le18$ for $V$ give the
shape of $U$ and $V$ with $\deg u_1\le13$ and $\deg v_0\le9$, and the top forms
$\lambda z^3x^{12}$, $\lambda'z^2x^8$ of Lemma~\ref{coord} show that $\deg u_3=12$, $\deg v_2=8$
and that $u_1$ has no term of degree $13$ and $v_0$ no term of degree $9$. For
$(m,n)=(2,3)$ the bracket changes sign, which is absorbed in $J'$. Since
$\{z^af,z^{a'}g\}=(a\,fg'-a'f'g)\,z^{a+a'-1}$ for $f,g\in K[x]$, where
$\{F,G\}:=F_zG_x-F_xG_z$, the coefficients of $z^4,z^3,z^2,z,1$ in (S2) are
\begin{align}
&3u_3v_2'-2u_3'v_2=J',\label{w4}\\
&3u_3v_1'-u_3'v_1+2u_2v_2'-2u_2'v_2=0,\label{w3}\\
&3u_3v_0'+2u_2v_1'-u_2'v_1+u_1v_2'-2u_1'v_2=-2J'(\kappa+x),\label{w2}\\
&2u_2v_0'+u_1v_1'-u_1'v_1-2u_0'v_2=0,\label{w1}\\
&u_1v_0'-u_0'v_1=J'(\kappa+x)^2.\label{w0}
\end{align}
\begin{lemma}\label{normal}
If \textup{(S1)--(S2)} has a solution, it has one with $u_0(0)=v_0(0)=0$, with no term of
degree $8$ in $u_2$, and with $u_3=p_3$, $v_2=q_2$, $J'=2^{19}\cdot27\cdot19$, where
\begin{align*}
q_2&=x^8+21x^6+22x^5+\tfrac{1183}{8}x^4+423x^3+\tfrac{6721}{16}x^2+\tfrac{13679}{8}x+\tfrac{268777}{256},\\
p_3&=x^{12}+\tfrac{63}{2}x^{10}+33x^9+\tfrac{6195}{16}x^8+981x^7+\tfrac{40989}{16}x^6+\tfrac{78783}{8}x^5
+\tfrac{3531639}{256}x^4\\
&\qquad+\tfrac{617825}{16}x^3+\tfrac{31456311}{512}x^2+\tfrac{11753097}{256}x+\tfrac{291742453}{4096}.
\end{align*}
One has $p_3^2-q_2^3=884736\,(16x^5+248x^3+296x^2+1001x+4426)$.
\end{lemma}
\begin{proof}
The system is preserved by: multiplying $U$ and $V$ by non-zero constants; adding constants
to $U$ and $V$; replacing $U$ by $U-\alpha V$; the translation $x\mapsto x+\tau$ (with $\kappa$
replaced by $\kappa+\tau$); and the substitution $(z,x)\mapsto(\mu z,\mu^2x)$ (with $\kappa$
replaced by $\kappa/\mu^2$). So we may assume that $u_3$ and $v_2$ are monic, that $v_2$ has no
term of degree $7$, that $u_0(0)=v_0(0)=0$ and that $u_2$ has no term of degree $8$. Consider
equation \eqref{w4} for monic $u_3$, $v_2$ of degrees $12$, $8$, with no term of degree $7$ in
$v_2$. The substitution $x\mapsto\nu x$, followed by division by $\nu^{12}$ and $\nu^8$,
preserves these conditions and multiplies $J'$ by $\nu^{-19}$ and the coefficient $b_6$ of
$x^6$ in $v_2$ by $\nu^{-2}$. For $J'=1$ the ideal of the equation has dimension $0$ and degree $19$, so that there are at
most $19$ solutions, and $b_6^{19}=3^{13}7^{19}/(2^{38}19^2)$ on each of them (Gr\"obner basis,
Singular \cite{Singular}, ancillary script); since $b_6\ne0$, the $19$ substitutions with
$\nu^{19}=1$ give $19$ distinct solutions from one, so the solutions with $J'=1$ form a single
orbit, and
therefore all solutions with $J'\ne0$ form a single orbit under $x\mapsto\nu x$,
$\nu\in K^\times$. The pair $(p_3,q_2)$ is a solution, with $J'=2^{19}\cdot27\cdot19$ (ancillary
script). Hence $b_6\ne0$ for every solution, and using $(z,x)\mapsto(\mu z,\mu^2x)$ we may
assume $b_6=21$; the solutions with $b_6=21$ are $(p_3(x),q_2(x))$ and $(p_3(-x),q_2(-x))$,
the second with $J'=-2^{19}\cdot27\cdot19$. The substitution $(z,x)\mapsto(iz,-x)$, $i^2=-1$,
followed by the multiplication of $U$ by $i$ and of $V$ by $-1$, preserves the system and the
normalisations and exchanges the two.
\end{proof}
\begin{proposition}\label{nosol}
The system \textup{(S1)--(S2)}, normalised as in Lemma~\ref{normal}, has no solution.
\end{proposition}
\begin{proof}[Proof (exact computation)]
With $u_3=p_3$, $v_2=q_2$ and $J'=2^{19}\cdot27\cdot19$, each of \eqref{w3}, \eqref{w2},
\eqref{w1} is, coefficient by coefficient, a system of linear equations with rational
matrix: \eqref{w3} in the coefficients of $u_2,v_1$; then \eqref{w2} in those of $v_0,u_1$
and in $\kappa$; then \eqref{w1} in those of $u_0$; the right-hand sides depend on the
solutions of the previous steps. Reducing each matrix to echelon form expresses the pivot
unknowns through the others, and the rows without pivot give \emph{conditions}, polynomials
with rational coefficients in the unknowns which remain free, which vanish on every
solution. Carrying this out (ancillary script): \eqref{w3} leaves the coefficients $v_{1,7}$,
$v_{1,8}$ of $x^7,x^8$ in $v_1$ free and gives no condition; \eqref{w2} leaves the
coefficients $u_{1,11}$, $u_{1,12}$ of $x^{11},x^{12}$ in $u_1$ and $\kappa$ free and gives no
condition; \eqref{w1} determines $u_0$ and gives $8$ conditions; finally the coefficients of
\eqref{w0} give $21$ conditions. These $29$ polynomials, of degrees $3$ and $4$ (they are not claimed to be linearly
independent), generate the
unit ideal of $\mathbb Q[v_{1,7},v_{1,8},u_{1,11},u_{1,12},\kappa]$ (Gr\"obner basis, SymPy).
\end{proof}
As an independent confirmation, the $82$ equations of the normalised system in its $56$
unknowns, without any elimination, also generate the unit ideal (Gr\"obner basis, Singular;
optional step of the script). As a check of the procedure, the script applies the same
elimination to a pair $(U,V)$ with $u_3=p_3$, $v_2=q_2$ and randomly chosen $u_2,u_1,u_0,v_1,v_0$,
with the right-hand side of (S2) replaced by its bracket: the conditions then vanish at the
chosen values, and no longer do so after the right-hand side is modified.

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S2) by
Lemmas~\ref{left}--\ref{coord}, hence a normalised one by Lemma~\ref{normal}, contradicting
Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{left}--\ref{normal}). The inputs
are (D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Theorem 2.6, Remarks 1.8, 2.5, 2.10, Corollaries 5.7, 7.4, Propositions 1.13, 2.1, 3.7,
3.9, 5.13, 5.14, 5.16, 5.17, 5.18, 5.19, 7.3]{GGV1}, as indicated. The condition on
$\operatorname{Succ}_P(1,0)$ in the standing data is the one of
\cite[Corollary 5.21(4)]{GGV1}, which is established there for the standard pairs attached
to a minimal counterexample; the theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Proposition~\ref{nosol}; the statements on
equation \eqref{w4} in Lemma~\ref{normal}; the arithmetic of Remark~\ref{roots} and
Lemma~\ref{corner}; the leading terms in Lemma~\ref{coord} (ancillary file
\texttt{verify\_135.py} in the folder \texttt{anc}; SymPy, and Singular for the number of
solutions of \eqref{w4}, for which the script writes the input file). The result depends on
the correctness of these computations.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; on the
pairs with the same starting triple whose polynomial $h$ has more than one root (see
Remark~\ref{roots}); on the third shape of maximal degree $135$ with starting corner
$(9,36)$ in \cite{GGV4}, which has the corners $(9,24)$ and $(11/3,8)$; a new bound on the
degree of a counterexample. The completeness of the list of \cite{GGV4} is not re-examined.
\item \cite[Proposition 7.3 and Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, are
stated in \cite{GGV1} with the indication that their proofs mimic those of Proposition 7.1
and Corollary 7.2; they are applied here to Laurent translates, as in
\cite[Section 8]{GGV1} and \cite{GGHV22}. The references \cite{GGV4} and \cite{GGHV22} are
arXiv preprints.
\item The argument has been prepared by the author with AI assistance (Claude, Anthropic).
Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}


\begin{thebibliography}{99}
\bibitem{GGV1} C.~Valqui, J.~A.~Guccione, J.~J.~Guccione, \emph{On the shape of possible
counterexamples to the Jacobian Conjecture}, J. Algebra \textbf{471} (2017), 13--74,
\href{https://doi.org/10.1016/j.jalgebra.2016.08.039}{doi:10.1016/j.jalgebra.2016.08.039};
arXiv:1401.1784v3. Author order as in the journal; statement numbers refer to the arXiv
version v3.
\bibitem{GGV4} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{Some algorithms
related to the Jacobian Conjecture}, arXiv:1708.07936v1.
\bibitem{GGHV17} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{The Jacobian
Conjecture: discarding infinite families using intersection numbers}, arXiv:1708.09367v1 (2017).
\bibitem{GGHV19} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{The Jacobian
conjecture: approximate roots and intersection numbers}, Pro Mathematica \textbf{30} (2019),
no.~60, 51--89.
\bibitem{GGHV22} J.~A.~Guccione, J.~J.~Guccione, R.~Horruitiner, C.~Valqui, \emph{Increasing the
degree of a possible counterexample to the Jacobian Conjecture from 100 to 108},
arXiv:2204.14178.
\bibitem{Singular} W.~Decker, G.-M.~Greuel, G.~Pfister, H.~Sch\"onemann, \emph{Singular 4-4-1 ---
A computer algebra system for polynomial computations}, \url{https://www.singular.uni-kl.de} (2025).
\end{thebibliography}
\end{document}